\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{fancyvrb}
\usepackage[bottom]{footmisc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The eight- and nine-colour Sidon-Ramsey numbers},
  pdfauthor={Yang-Guang Yang},pdfsubject={Ramsey theory and Sidon sets}}
\newcommand{\SR}{\operatorname{SR}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\begin{center}
{\LARGE\bfseries The eight- and nine-colour\\[3pt] Sidon--Ramsey numbers\par}
\vspace{12pt}
{\large \href{https://orcid.org/0000-0001-9236-7544}{Yang-Guang Yang}\textsuperscript{*}\par}
\vspace{7pt}
{\small Version 2, 22 December 2026\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\footnotetext[1]{Corresponding author. \href{mailto:yangyangguang1991@gmail.com}{\texttt{yangyangguang1991@gmail.com}}}
\endgroup
\begin{abstract}
We prove that the nine-colour Sidon--Ramsey number is $\SR(9)=103$.
Here the Sidon condition includes sums with equal summands.
Rold\'an-Pensado, Raggi and Garibay constructed a partition of $[102]$
into nine Sidon sets. We exclude such a partition of $[103]$ by a
computer-assisted proof. After enumerating the largest colour classes,
we search their complements by exact cover. A charge depending on class
size orders the remaining candidates of different sizes by a common
price. Whenever the required price range exceeds the stored list, we
search the unused points directly. The same method gives another proof
of $\SR(8)=83$, a value obtained independently by Rakhmanov and Stevens.
We exhibit a partition of $[82]$ inequivalent to both examples in
Stevens's public supplement under colour permutations and reflection.
We give explicit witnesses for both lower bounds and a complete C++17
implementation of both upper-bound searches.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 05D10. Secondary 11B13.}

\section{The two thresholds}
Write $[n]=\{1,\ldots,n\}$. A set $A$ of integers is \emph{Sidon} if the
sums $a+b$ with $a,b\in A$ and $a\le b$ are all distinct. In particular,
$a+a$ is included. Equivalently, the positive differences between elements
of $A$ are distinct. Indeed, an equality $x-y=u-v>0$ gives $x+v=u+y$,
which is nontrivial unless $(x,y)=(u,v)$. Conversely, in an equality
$a+b=c+d$ between different sorted pairs we may take $a<c$, and then
$c-a=b-d>0$. The pairs are different since $a<c\le d<b$.

Let $\SR(q)$ denote the least $n$ for which $[n]$ admits no partition into
at most $q$ Sidon sets. An overlapping cover gives a partition by assigning
each point to one of the sets containing it. Empty classes may be added,
and restricting a partition to a shorter interval preserves the condition.

Liang, Li, Xiu and Xu determined the values for up to five colours~\cite{liang}.
Espinosa-Garc\'ia and Pellicer determined the six- and seven-colour
values~\cite{ep}. Rold\'an-Pensado, Raggi and Garibay~\cite[Table~1]{rrg}
reported $82\le\SR(8)\le86$ and $103\le\SR(9)\le109$.
Their subsequent repository record credits Maksim Rakhmanov and
Scott Stevens with independent determinations of $\SR(8)=83$~\cite{credit}.
Stevens contributed the public proof and computational supplement on
14 December 2026~\cite{stevens}, before the first version of this paper.

Our main result follows from the exclusion at length $103$ and
the known construction at length $102$.
\begin{theorem}[Nine colours]\label{main}
We have $\SR(9)=103$.
\end{theorem}
The same algorithm gives another proof of the following result.
\begin{theorem}[Rakhmanov and Stevens]\label{eight}
We have $\SR(8)=83$.
\end{theorem}

\clearpage
Our reduction to classes of maximum size and our use of integer weights
build on Rold\'an-Pensado, Raggi and Garibay~\cite[Sections~4 and~5.5]{rrg}.
Stevens already uses an adaptive average-cost bound in a weighted exact
cover search for eight colours~\cite{stevens}.
Here a size-dependent charge handles mixed row sizes in one ordered list.
Bounds on the residual budget also prune partial families of large rows.
An exhaustive fallback handles every case beyond the stored price cut.

The main computational difficulty is the number of ways to choose
disjoint classes of maximum size. A lower bound on the cost of the
classes still to be chosen gives an upper bound on the price of the
cheapest remaining class of smaller size. We use this observation to
reject partial families and to restrict the search of each complement.

\section{Two explicit lower bounds}\label{positive}
In a word of length $N$, the digit in position $i$ gives the colour of
$i\in[N]$. The word for $N=102$ encodes the partition of
Rold\'an-Pensado, Raggi and Garibay~\cite{rrg,data}, with the classes
numbered in the order of their data file. We include it to make the
lower bound $\SR(9)\ge103$ directly verifiable. The word for $N=82$
gives our eight-colour example.

The adjacent strings in each pair of parentheses form one word.
For each colour the Python~3 code collects the positive differences
in $D$ and the unordered sums, including the diagonal, in $S$.
\begin{Verbatim}[fontsize=\small]
nine = ("1231245637858765817169932149226454"
        "8621789429441977853857392665633835"
        "4576124211869573288139495628767413")
eight = ("78557374432168861451822477626323178478352"
         "58435416651856231674325746481513673282817")

def verify(word, n, q):
    if len(word) != n or set(word) != set("123456789"[:q]):
        raise ValueError("invalid colouring")
    sizes, nd, ns = [], 0, 0
    for c in sorted(set(word)):
        A = [i for i, a in enumerate(word, 1) if a == c]
        k = len(A)
        D = {x-y for x in A for y in A if x > y}
        S = {x+y for x in A for y in A if x >= y}
        if 2*len(D) != k*(k-1) or 2*len(S) != k*(k+1):
            raise ValueError("collision")
        sizes.append(k)
        nd += len(D)
        ns += len(S)
    print(sorted(sizes), nd, ns)

verify(nine, 102, 9)
verify(eight, 82, 8)
\end{Verbatim}
Each position has one colour. In each class of size $k$, the sets
have the required sizes $\binom{k}{2}$ and $\binom{k+1}{2}$, respectively.
The table sums these counts over the classes. Superscripts indicate
multiplicities.
\begin{center}
\begin{tabular}{rlrr}
\toprule
$N$ & Class sizes & Differences & Sums\\
\midrule
102 & $12^4,11^4,10$ & 529 & 631\\
82 & $11^2,10^6$ & 380 & 462\\
\bottomrule
\end{tabular}
\end{center}
Thus $\SR(9)\ge103$ and $\SR(8)\ge83$.

\paragraph{Comparison at length 82.}
In our word the first and last digits are both $7$. In the order of
the classes in Stevens's data~\cite{stevens}, the endpoint colours are
$(1,2)$ in partition~A and $(7,5)$ in partition~B. Permuting colours
or reflecting $i\mapsto83-i$ preserves equality of the endpoint colours.
This proves inequivalence to these two partitions. We make no claim
to classify all partitions of $[82]$.

\section{Enumerating the largest classes}\label{sizes}
We call a possible colour class a \emph{row}. Let $(n,q,b)$ be
$(83,8,11)$ or $(103,9,12)$. First we show computationally that $b$
is the maximum row size. This step needs no prior bound on the length
of a Golomb ruler.

\subsection{Growing a row}
Use positions $0,\ldots,n-1$ for computation. Start a normalised row at
zero and choose the second point in every possible way. Let $x$ be
the last point of the current row $A$, let $D$ be its positive difference
set, and put $H=\{x-a:a\in A\}$. The choice $y=x+g$ with $g>0$ adds
the distinct differences $H+g$. Accept the choice precisely when
$(H+g)\cap D=\varnothing$, then replace $D$ by $D\cup(H+g)$ and $H$
by $\{0\}\cup(H+g)$. Every valid extension occurs exactly once.

If $h$ more points are needed, the $h$ future consecutive gaps are
distinct positive integers outside $D$. Their sum is at least the sum
of the $h$ smallest positive integers outside $D$. Stop when even this
sum would put the last point beyond $n-1$. For a proposed next point
$y$, the further $h-1$ gaps require at least $h(h-1)/2$ positions.
Both tests use necessary conditions only.

For each completed normalised row of size $b$, try every larger last
point as a possible $(b+1)$st point, checking all pair sums. Also record
all translates of the row contained in the interval. A row of size
greater than $b$ would, after translation, supply a successful extension
of its first $b$ points. The enumeration gives the following counts.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$ & $b$ & Normalised rows & All translates & Successful extensions\\
\midrule
83 & 11 & 7\,744 & 15\,958 & 0\\
103 & 12 & 36\,110 & 79\,808 & 0\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Size profiles}
Call a row of size $b$ large and let $r$ count such rows. With $s_i$
the sizes of the $q$ rows, including any empty rows, we have
\begin{equation}\label{deficit}
 \sum_{i:\,s_i<b}(b-1-s_i)=r-\bigl(n-q(b-1)\bigr).
\end{equation}
The left side is nonnegative. If $r<6$, distributing this deficit yields
exactly the following residual profiles.
\begin{center}
\begin{tabular}{cccl}
\toprule
$n$ & $r$ & Deficit & Remaining sizes\\
\midrule
83 & 3 & 0 & $10^5$\\
83 & 4 & 1 & $10^3,9$\\
83 & 5 & 2 & $10,9^2$ or $10^2,8$\\
103 & 4 & 0 & $11^5$\\
103 & 5 & 1 & $11^3,10$\\
\bottomrule
\end{tabular}
\end{center}
For $r\ge6$ we first select six large rows. At $n=83$ there is no
such disjoint family, as established below. At $n=103$ the remaining
$31$ points must form three rows of sizes at most $12$, hence of sizes
\begin{equation}\label{tails}
 (12,12,7),\ (12,11,8),\ (12,10,9),\ (11,11,9),\ (11,10,10).
\end{equation}
Subtracting the three sizes from $12$ gives nonnegative deficits
with sum five. The partitions of five into at most three parts give
precisely these triples. This search includes all cases with more
than six large rows.

\section{An exact cover test with integer prices}\label{cover}
We describe the implementation printed in the appendix. All prices are
integers. There are two stages. We select disjoint large rows in order,
then complete their complement. A price bound on the second stage
also limits the first.

\subsection{Prices and row lists}
Give each $x\in[n]$ a nonnegative integer weight $w(x)=w(n+1-x)$. The arrays
$w_8$ and $w_9$ in the appendix give the left halves, including the
middle position. Write $c(A)=\sum_{x\in A}w(x)$ for any subset.
The price inequalities hold for any such weights. The chosen arrays
favour rows near the centre. Only the listed integer values enter the
proof, and no optimality property is required.

Form a list $L$ of all large rows, ordered by $c$. For the profiles
with $r=3,4$ at $n=83$ or $r=4,5$ at $n=103$, the other rows have
size $b-1$ or $b-2$. Assign price
\[
 P(A)=c(A)+a\,\mathbf{1}_{\{|A|=b-2\}}
\]
to these rows. A single list $S$, ordered by $P$, contains every such
row of price at most $C$. In both lists, break ties lexicographically
by the pair of unsigned words encoding the set, lower word first.
Bit $i$ of the full mask represents point $i+1$.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$n$ & $c([n])$ & $a$ & $C$ & \multicolumn{2}{c}{Rows in $S$}\\
\cmidrule(lr){5-6}
 & & & & Size $b-1$ & Size $b-2$\\
\midrule
83 & 2\,470\,554 & 101\,000 & 319\,000 & 694\,538 & 3\,144\,240\\
103 & 2\,365\,304 & 93\,500 & 278\,000 & 5\,601\,884 & 6\,783\,898\\
\bottomrule
\end{tabular}
\end{center}

To construct $S$, grow rows as in Section~\ref{sizes}, allowing every
starting point except the final position, since each row must contain
at least two points. For a suffix beginning at $x$, let $F(x,h)$ be the
minimum weight of any $h$ distinct points there, ignoring the Sidon
condition. Set $F(x,0)=0$ and $F(n+1,h)=+\infty$ for $h>0$. Then
\[
 F(x,h)=\min\{F(x+1,h),\, w(x)+F(x+1,h-1)\}
 \qquad (h>0).
\]
The implementation shifts the position indices down by one. If the
price already paid, including any charge, plus $F(x,h)$ exceeds $C$,
no extension in this suffix is required. The analogous test after
choosing $x$ skips that choice only. Thus the cut cannot remove a row
of price at most $C$.

Let $p_j$ be the minimum \emph{uncharged} cost of a row of size $b-j$
for $0\le j\le2$. Each smaller size occurs below the cut, and at
fixed size the charge is constant. The list minima therefore give
\[
\begin{array}{c|rrr}
 n & p_0 & p_1 & p_2\\ \hline
 83 &358068&206523&125943\\
 103&268850&182329&118779
\end{array}.
\]

\subsection{Completing a complement}
Suppose $U$ must be partitioned into $m$ rows, of which $s$ have size
$b-2$ and the others size $b-1$. The state satisfies
\[
 |U|=m(b-1)-s,\qquad 0\le s\le m,\qquad B=c(U)+sa.
\]
Thus the total price $B$ of a completion is known before its rows
have been chosen.

\begin{lemma}\label{mean}
Suppose $m\ge2$ and a completion of $U$ exists. Its first row in the
total order defined by price and the mask tie-break has price at most
$\lfloor B/m\rfloor$. If this bound is at most $C$, that row belongs
to $S$. In this case, if the selected prefix is an initial segment
of a sorted solution, it suffices to try the rows of $S$ through that
bound which lie in $U$, meet an unfilled size quota and follow the
prefix.
\end{lemma}
\begin{proof}
Fix a full completion and sort its rows in the stated total order.
Its first remaining price cannot exceed the average of the remaining
prices. If this average bound is at most $C$, the first remaining row
occurs in $S$ after the selected prefix, with all ties resolved by the
same total order. Removing a row $A$ replaces $s$ by
$s'=s-\mathbf{1}_{\{|A|=b-2\}}$ and $B$ by
$B-P(A)=c(U\setminus A)+s'a$. The size identity becomes
$|U\setminus A|=(m-1)(b-1)-s'$, so the state invariants persist.
For every full solution the sorted path thus survives until the
last row or a transfer to direct search. An arbitrary prefix need not
extend in the same order.
\end{proof}

For $m=1$ we test the entire complement by pair sums. Its size is
forced by the quotas. If the mean bound exceeds $C$, we discard the
order constraint and enumerate the remaining rows directly in
nonincreasing order of size. This may revisit completions but preserves
the decision. The following pseudocode uses $j$ for the first eligible
list index and $[E]$ for the indicator of $E$.
\begin{Verbatim}[fontsize=\small]
Complete(U, m, s, B, j):
    if m = 1: return Sidon(U)
    if floor(B/m) > C: return Direct(U, m, s)
    for i from j while i is in S and P(S[i]) <= floor(B/m):
        A = S[i]
        t = s - [size(A) = b-2]
        if A is contained in U and 0 <= t <= m-1:
            if Complete(U minus A, m-1, t, B-P(A), i+1):
                return true
    return false
\end{Verbatim}

In the direct search, with $u$ points and $m$ rows left, the largest
remaining size is at least $\lceil u/m\rceil$. Try each admissible
size down to this bound, omitting choices that leave too few points
for the other rows. With fixed quotas the next size is forced. For a
proposed size, take points in increasing order, maintaining the set of
pair sums including the diagonal. The new sums when appending $x$ are
$x+y$ for each old $y$, and $2x$. These sums are distinct from one
another, so the only possible collisions are with old sums. Undo all
insertions on backtracking. The cases of $28$ points at $n=83$ and
$31$ points at $n=103$ use the same procedure with size ranges
$[8,10]$ and $[7,12]$, respectively, without fixed quotas. In these
two ranges the total size enforces exactly the profiles already listed.

\subsection{Choosing large rows without losing ties}
Fix a target $t$ of large rows. For $t<6$ these are all the large
rows. For $t=6$ take the first six in the order of $L$ and allow the
direct search to find any further large rows. The recursion always uses
increasing indices. For eight colours both orientations are searched.
For nine colours, when the first row $A$ has a larger word pair than
its reflection, require that the second row have the same cost as $A$.

\begin{lemma}\label{reflection}
The preceding reflection rule preserves the existence of a partition.
\end{lemma}
\begin{proof}
If the minimum cost among large rows of a solution is attained at
least twice, the first two rows are tied in the sorted solution and
pass the rule. Otherwise the cheapest large row is unique. Reflecting
all classes preserves disjointness, coverage, the Sidon property and
all costs, so one orientation puts its cheapest row in the permitted
order relative to its reflection. The proof applies also when the
solution has more than six large rows.
\end{proof}

Let $T$ be the uncharged weight of the unused points, $d$ the number
of large rows still to choose, and $G$ a lower bound for the cost of
the final complement. In a fixed profile with $m=q-t$ and $s$ short
rows use $G=(m-s)p_1+sp_2$. For eight colours with $t\ge5$ use zero.
For nine colours with $t=6$, equation~\eqref{tails} gives the bound
\[
 G=\min\{p_0+p_2,\,2p_1,\,p_1+2p_2\}=364658.
\]
For the first three triples use the cost of one row of size $12$
and of a second of size at least $10$, using $p_0,p_1\ge p_2$.
For the other two triples use the last two terms, respectively.

\begin{lemma}\label{budget}
Suppose $d\ge1$. If the next large row has cost $z$, then $dz+G\le T$ is necessary.
More generally, if $z_0$ bounds the cost of each of the $d$ remaining
large rows from below, each of these rows costs at most
$T-(d-1)z_0-G$. For a fixed residual profile of $m$ small rows, of which $s$ have size
$b-2$ and $m-s$ have size $b-1$, put
\[
 h=\left\lfloor\frac{T-dz_0+sa}{m}\right\rfloor.
\]
Call a small row compatible if its size occurs in the residual profile
and it avoids the points already used by large rows.
When $h\le C$, the absence of a compatible small row of price at
most $h$ excludes completion. If the cheapest such row
has price $v$, one may increase $G$ to $\max\{G,mv-sa\}$.
\end{lemma}
\begin{proof}
The costs of the large rows are nondecreasing and the complement costs
at least $G$. Subtracting the minimum cost of the other rows gives the
two large-row tests. In the fixed profile the small rows have total
price at most $T-dz_0+sa$. The cheapest has price at most $h$, and must
avoid every point already used. If such a row exists in the list,
every compatible row priced at most $h$ has price at least $v$ by
minimality. A row priced above $h$ also has price at least $v$ because
$v\le h$. Thus each small row in a completion has price at least $v$. Removing the $s$ charges proves the bound.
\end{proof}

The bound on the \emph{next} row can be too small for later rows.
Accordingly the algorithm builds two lists after the first row $A$.
The second row must cost at most $(T-G)/(t-1)$, whereas the list for
all partners goes up to $T-(t-2)c(A)-G$. Both lists exclude rows
meeting $A$ and rows with index at most that of $A$. After choosing the second row, keep only later
disjoint rows from the longer list that satisfy the individual bound in
Lemma~\ref{budget}. Each later choice scans this ordered list after
the previous index and checks disjointness with all selected points.
Too few remaining indices imply failure. For $d>0$ the first unused
index in the list gives a valid lower bound even if that row later
fails the disjointness test.

The implementation stores price prefixes of $S$ for partial choices of
large rows. At depth $j$ a prefix is filtered for compatibility with
the first $j$ large rows and for sizes allowed in the profile. To extend
a prefix through price $u$, first extend its parent through $u$, then
append precisely the compatible items priced above the old limit and
at most $u$. Initial limits are zero. For the displayed weights, the
eight-colour instance has only three zero-weight positions and the
nine-colour instance has only one. The minimum stored row sizes are
nine and ten, respectively. Hence every stored price is strictly positive, so
the initial limit omits no row. Induction on depth proves that this operation preserves the sorted
prefix, including all boundary ties. The cache at a depth is reset
before a different choice at that depth is used.

At a leaf with $t$ large rows, the procedure \texttt{finish} uses the
cache for $t-1$ rows. It tests each candidate against \emph{all} occupied
points, including the last large row and any selected small rows. The
cache therefore supplies a superset of the needed candidates. An
extension can append entries during recursion, but the caller copies
its candidate before descending and resumes by index, so no reference
into a reallocated vector is retained.

\section{Outcome of the exhaustive searches}\label{outcome}
The table records the nine-colour exclusion and the separate
eight-colour computation with the same framework. A family is counted when the recursion has selected $t$ disjoint large rows and
is about to consider their complement. The penultimate column counts
transfers from the price-ordered search to direct enumeration because
of the cut. The last column counts tests of a final row in either
search. For the cases handled directly from the outset, there is no
transfer. All terminal tests failed.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$ & $t$ & Families reached & Transfers & Final tests\\
\midrule
103 & 4 & 9\,549\,745\,922 & 8\,331 & 20\,950\\
    & 5 & 46\,201\,900 & 219 & 392\\
    & 6 & 24\,809 & 0 & 113\\
\midrule
83 & 3 & 128\,289\,414 & 22 & 2\,838\\
   & 4 & 5\,950\,373 & 0 & 42\\
   & 5 & 2\,142 & 0 & 2\\
   & 6 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}

The family counts depend on ordering and pruning. In particular, the
six-row search on $[83]$ uses the zero lower bound for the complement.
Every disjoint family would meet that bound. The count zero in this
case therefore excludes six disjoint large rows even without a condition
on their complement.

\clearpage
\begin{proof}[Proof of Theorems~\ref{main} and~\ref{eight}]
The two colourings in Section~\ref{positive} give the lower bounds.
The row enumeration bounds the class sizes, so
\eqref{deficit} and \eqref{tails} exhaust the possibilities.
Lemma~\ref{reflection} preserves a choice of large rows from any
solution, and Lemma~\ref{budget} preserves that choice at every depth.
For its complement, Lemma~\ref{mean} and the direct search preserve a
successful path if a completion exists. The finite calculations in
the table found no successful path. Thus $[83]$ has no eight-colour
partition and $[103]$ has no nine-colour partition.
\end{proof}

\paragraph{Scope of the computation.}
Both exclusions are computer-assisted. The counts describe the
search and do not by themselves prove nonexistence. The words in
Section~\ref{positive} and the program in Appendix~\ref{implementation}
include all data needed to verify the two thresholds. In particular,
the program generates all candidate lists from the integer arrays
in its source.

\paragraph{Use of computational tools.}
OpenAI Codex was used to develop the arguments, construct the
eight-colour example, implement and run the searches, check the
calculations and references, and prepare and revise the manuscript.
The computations have not been formalised in a proof assistant.

\paragraph{Version note.}
Version~1 omitted the prior determinations of $\SR(8)$
recorded in~\cite{stevens,credit}. Its first eight-colour partition
is a reflection and reordering of partition~B in~\cite{stevens}.
This version removes that example, corrects the attribution and
distinguishes the retained example from both earlier ones. It also
gives a short check of both lower bounds, clarifies the pruning
arguments and makes the weight indexing explicit. The values are
unchanged.

\clearpage
\appendix
\section{Reproducing the computations}\label{implementation}
All executable listings are literal ASCII in \texttt{main.tex}.
The following Python~3 commands extract the lower-bound check from
Section~\ref{positive} and the upper-bound program from this appendix
into the current directory. They require only the standard library.
\begin{Verbatim}[fontsize=\small]
from pathlib import Path
text = Path("main.tex").read_text(encoding="ascii")

def extract(marker, filename):
    first = text.index(marker)
    last = text.index("\\end" + "{Verbatim}", first)
    Path(filename).write_bytes(text[first:last].encode("ascii"))

extract('nine = ("' + '123124', "words.py")
extract("// Integer positions " + "are zero-based.", "cover.cpp")
\end{Verbatim}
The following commands use GCC on a 64-bit Linux system. The program
uses the compiler's count-trailing-zeros intrinsic on nonzero words.
\begin{Verbatim}[fontsize=\small]
python3 words.py
g++ -std=c++17 -O3 -pthread cover.cpp -o cover
./cover 8 2 3 6
./cover 9 6 4 6
\end{Verbatim}
The first command verifies the words and prints the class sizes and
the two totals. The arguments to \texttt{cover} are the number of
colours, worker count and inclusive range of $t$. The lists are
shared. Each worker has its own prefixes. For nine colours $S$
contains $12\,385\,782$ rows. Allow several gigabytes of memory and
adjust the worker count if needed. Atomic increments assign each
starting index to one worker.

Each \texttt{result} line gives $t$, the counts of first rows and pairs
passing the initial tests, families reached, transfers, calls to direct
enumeration and final tests. A partition, six disjoint eleven-point
rows at $n=83$ or a failed consistency check triggers an exception.
Require a successful exit and the last line \texttt{complete 8 4} or
\texttt{complete 9 3}, respectively. Runs with GCC~14.2.0 and
Clang~19.1.5 gave the counts in Section~\ref{outcome} in all seven cases.

Point and difference masks have two unsigned 64-bit words. All
positions and distances used by the algorithm are at most $102$.
The shift routine treats shifts by zero and by at least $64$ separately. The sum
indices are at most $204$. The scan for unused gaps needs at most
$\binom{12}{2}+11$ indices. All weights are at most $75\,675$, and
$10^7$ exceeds every attainable suffix cost. Even adding the price
of a row to this sentinel, or multiplying a row cost by the number of
colours, stays below $2^{31}$. The nonnegative budgets divided in
\texttt{finish} use integer division. If the numerator of the optional
bound $h$ is negative in \texttt{large}, the code skips that test.
This can only enlarge the search. Counts have separate unsigned 64-bit storage. The
decision tests are independent of those counters, except for the
explicit consistency check on the last two eight-colour counts.

As a separate check we used an array of marks starting at zero
and a Boolean array for used differences. For each proposed $y$ we
tested all $y-x$ for earlier $x$, marked them for the recursive call
and unmarked them on return. With the same gap bounds, the sorted
largest-row lists agreed exactly. The extension tests numbered
$8\,214$ at $n=83$ and $43\,698$ at $n=103$, with no success.

\clearpage
\subsection*{C++17 listing}
\begin{Verbatim}[fontsize=\footnotesize,baselinestretch=0.97]
// Integer positions are zero-based. The two words denote [0,63] and [64,127].
#include <algorithm>
#include <atomic>
#include <cstdint>
#include <cstdlib>
#include <iostream>
#include <stdexcept>
#include <thread>
#include <utility>
#include <vector>
#ifdef _MSC_VER
#include <intrin.h>
#endif
using U = uint64_t;
using namespace std;
static void verify(bool pass, const char *msg) {
  if (!pass)
    throw runtime_error(msg);
}
static int index1(U x) {
#ifdef _MSC_VER
  unsigned long k;
  _BitScanForward64(&k, x);
  return int(k);
#else
  return __builtin_ctzll(x);
#endif
}
struct Bits {
  U a = 0, b = 0;
  inline bool empty() const { return (a | b) == 0; }
  inline int pop() {
    if (a) {
      int i = index1(a);
      a &= a - 1;
      return i;
    }
    int i = index1(b);
    b &= b - 1;
    return i + 64;
  }
  inline void set(int i) {
    if (i >= 64)
      b |= U(1) << (i - 64);
    else
      a |= U(1) << i;
  }
  inline bool at(int i) const { return i < 64 ? (a >> i) & 1 : (b >> (i - 64)) & 1; }
  inline Bits operator|(Bits y) const { return {a | y.a, b | y.b}; }
  inline Bits skip(Bits y) const { return {a & ~y.a, b & ~y.b}; }
  inline bool disjoint(Bits y) const { return ((a & y.a) | (b & y.b)) == 0; }
  inline Bits inc(int i) const {
    if (!i)
      return *this;
    if (i >= 64)
      return {0, a << (i - 64)};
    return {a << i, (b << i) | (a >> (64 - i))};
  }
  inline bool operator<(Bits y) const { return a == y.a ? b < y.b : a < y.a; }
};
struct Item {
  Bits row;
  int cost, len;
};
bool compare(Item x, Item y) {
  return x.cost != y.cost ? x.cost < y.cost : x.row < y.row;
}
constexpr int w8[] = {75675, 73289, 70011, 69102, 64695, 62095, 58728, 56101, 54100,
                      49570, 48371, 45381, 42827, 41706, 40073, 38016, 34848, 30591,
                      27770, 26825, 24107, 21997, 22933, 19837, 15549, 19278, 13310,
                      12996, 12623, 12187, 10452, 7292,  5785,  4602,  6421,  5867,
                      5166,  2017,  1794,  1290,  0,     0};
constexpr int w9[] = {52897, 53589, 52043, 51347, 49853, 48926, 47843, 46997, 46069,
                      44133, 42256, 40041, 39303, 37198, 34975, 34455, 32666, 31157,
                      29810, 28130, 25426, 24284, 22983, 22315, 20641, 18986, 18597,
                      16825, 16367, 16338, 14958, 13524, 12394, 11127, 10523, 9350,
                      8987,  8219,  7231,  5739,  5886,  5463,  4174,  4467,  3400,
                      2802,  1993,  1880,  1244,  1483,  1358,  0};
int n, big, K, cost[108], partial[108][15], sumTotal = 0;
Bits full;
int charge(Bits a) {
  int s = 0;
  while (!a.empty())
    s += cost[a.pop()];
  return s;
}
Bits reflect(Bits x) {
  Bits t;
  while (!x.empty())
    t.set(n - 1 - x.pop());
  return t;
}
bool distinct(Bits row) {
  bool sums[210] = {};
  while (!row.empty()) {
    int x = row.pop();
    if (sums[2 * x])
      return false;
    sums[2 * x] = true;
    Bits a = row;
    while (!a.empty()) {
      int y = a.pop();
      if (sums[x + y])
        return false;
      sums[x + y] = true;
    }
  }
  return true;
}
vector<Item> L, S;
int bonus, cut;
void setup(int q) {
  K = q;
  big = q + 3;
  n = q == 8 ? 83 : 103;
  cut = q == 8 ? 319000 : 278000;
  bonus = q == 8 ? 101000 : 93500;
  for (int i = 0; i < n; i++) {
    full.set(i);
    const int mirror = n - 1 - i;
    const int k = i < mirror ? i : mirror;
    cost[i] = q == 8 ? w8[k] : w9[k];
    sumTotal += cost[i];
  }
  for (int j = 1; j < 15; j++)
    partial[n][j] = 10000000;
  for (int x = n - 1; x >= 0; x--)
    for (int j = 1; j < 15; j++)
      partial[x][j] = min(partial[x + 1][j], partial[x + 1][j - 1] + cost[x]);
}
// At last mark x, back contains x-t for all previous marks t, including x.
// A proposed gap g adds back<<g. It must avoid the old difference set.
struct Generate {
  vector<Item> part;
  U normalCount = 0;
  int len, fee, limit;
  bool normal;
  void grow(int left, int x, Bits marks, Bits back, Bits dif, int paid) {
    if (left == 0) {
      if (normal) {
        normalCount++;
        for (int y = 0; y + x < n; y++) {
          Bits row = marks.inc(y);
          part.push_back({row, charge(row), len});
        }
        for (int y = x + 1; y < n; y++) {
          Bits row = marks;
          row.set(y);
          verify(!distinct(row), "one more point");
        }
      } else
        part.push_back({marks, paid, len});
      return;
    }
    int sum = 0;
    for (int i = 1, c = 0; c < left; i++)
      if (!dif.at(i)) {
        c++;
        sum += i;
      }
    if (x + sum >= n)
      return;
    for (int y = x + 1; y < n - (left - 1) * left / 2; y++) {
      if (!normal) {
        if (paid + partial[y][left] > limit)
          break;
        if (paid + cost[y] + partial[y + 1][left - 1] > limit)
          continue;
      }
      if (dif.at(y - x))
        continue;
      // All new distances are at most y < n, so the shift loses no marks.
      Bits extra = back.inc(y - x);
      if (!extra.disjoint(dif))
        continue;
      Bits extended = marks;
      extended.set(y);
      Bits all = dif | extra;
      extra.set(0);
      grow(left - 1, y, extended, extra, all, paid + cost[y]);
    }
  }
  void start(int x) {
    Bits v;
    v.set(x);
    grow(len - 1, x, v, {1, 0}, {}, cost[x] + fee);
  }
  void pairStart(int y) {
    Bits v;
    v.set(0);
    v.set(y);
    Bits t;
    t.set(y);
    grow(len - 2, y, v, v, t, cost[0] + cost[y]);
  }
};
template <class Fn> void distributed(int count, int threads, Fn fn) {
  atomic<int> index(0);
  vector<thread> pool;
  for (int j = 0; j < threads; j++)
    pool.emplace_back([&, j]() {
      for (;;) {
        int t = index.fetch_add(1);
        if (t >= count)
          break;
        fn(t, j);
      }
    });
  for (auto &t : pool)
    t.join();
}
void build(int len, int fee, int limit, bool normal, int threads,
           vector<Item> &dest) {
  vector<Generate> gen(threads);
  for (auto &g : gen) {
    g.len = len;
    g.fee = fee;
    g.limit = limit;
    g.normal = normal;
  }
  distributed(n - 1, threads, [&](int i, int id) {
    if (normal)
      gen[id].pairStart(i + 1);
    else
      gen[id].start(i);
  });
  U cnt = 0, normalCount = 0;
  for (auto &g : gen) {
    cnt += g.part.size();
    normalCount += g.normalCount;
  }
  dest.reserve(dest.size() + cnt);
  for (auto &g : gen) {
    dest.insert(dest.end(), g.part.begin(), g.part.end());
    vector<Item>().swap(g.part);
  }
  sort(dest.begin(), dest.end(), compare);
  for (size_t i = 0; i < dest.size(); i++) {
    verify(distinct(dest[i].row), "not Sidon");
    verify(!i || compare(dest[i - 1], dest[i]), "duplicate");
  }
  if (normal)
    cout << "normalised " << normalCount << endl;
  cout << "size " << len << " rows " << cnt << endl;
}
void maketables(int threads) {
  build(big, 0, 0, true, threads, L);
  verify(L.size() == (n == 83 ? 15958 : 79808), "unexpected largest count");
  build(big - 1, 0, cut, false, threads, S);
  int m1 = S.front().cost;
  build(big - 2, bonus, cut, false, threads, S);
  int m2 = 0;
  for (const auto &r : S)
    if (r.len == big - 2) {
      m2 = r.cost - bonus;
      break;
    }
  cout << "size " << n << " total " << sumTotal << " minima " << L.front().cost << " "
       << m1 << " " << m2 << " pool " << S.size() << endl;
}

struct Stats {
  U roots = 0, pairs = 0, local = 0, terminal = 0, over = 0, cheap = 0;
  U calls[9] = {}, maxima[10] = {};
  void add(const Stats &b) {
    roots += b.roots;
    pairs += b.pairs;
    local += b.local;
    terminal += b.terminal;
    over += b.over;
    cheap += b.cheap;
    for (int i = 0; i < 9; i++)
      calls[i] += b.calls[i];
    for (int i = 0; i < 10; i++)
      maxima[i] += b.maxima[i];
  }
};
struct Direct {
  Stats &stat;
  // Traverse all legal rows of a prescribed length, by pair sums.
  bool split(Bits av, int left, int slots, int largest, int smallest,
             int fixedShort = -1) {
    stat.local++;
    if (slots == 1) {
      if (left > largest || left < smallest ||
          (fixedShort >= 0 && left != big - 1 - fixedShort))
        return false;
      stat.terminal++;
      return distinct(av);
    }
    int nums[105], cnt = 0;
    for (Bits z = av; !z.empty();)
      nums[cnt++] = z.pop();
    verify(cnt == left, "size invariant");
    for (int l = largest; l >= smallest && l * slots >= cnt; l--) {
      if (cnt - l < smallest * (slots - 1))
        continue;
      if (fixedShort >= 0 && l != big - 1 - int(fixedShort == slots))
        continue;
      int seq[16];
      bool seen[210] = {};
      auto choose = [&](auto &self, int from, int used, Bits row) -> bool {
        if (used == l) {
          int rem = fixedShort < 0 ? -1 : fixedShort - int(l == big - 2);
          if (split(av.skip(row), left - l, slots - 1, l, smallest, rem))
            return true;
          return false;
        }
        for (int i = from; i <= cnt - (l - used); i++) {
          int x = nums[i];
          if (seen[2 * x])
            continue;
          int j = 0;
          while (j < used && !seen[x + seq[j]])
            j++;
          if (j != used)
            continue;
          seq[used] = x;
          for (j = 0; j <= used; j++)
            seen[x + seq[j]] = true;
          Bits tmp = row;
          tmp.set(x);
          if (self(self, i + 1, used + 1, tmp))
            return true;
          for (j = 0; j <= used; j++)
            seen[x + seq[j]] = false;
        }
        return false;
      };
      if (choose(choose, 0, 0, {}))
        return true;
    }
    return false;
  }
};

struct Cover {
  Stats stat;
  vector<Item> cache[11];
  int goal, normal, shorts, required;
  // Each maximum-class prefix retains a sorted list of compatible rows.
  Bits occupied[10];
  int cap[10] = {};
  void start(int d, Bits taken) {
    cache[d].clear();
    cap[d] = 0;
    occupied[d] = taken;
  }
  void ensure(int d, int u) {
    if (u <= cap[d])
      return;
    if (d > 1)
      ensure(d - 1, u);
    const auto &source = d == 1 ? S : cache[d - 1];
    auto i = upper_bound(source.begin(), source.end(), cap[d],
                         [](int p, const Item &t) { return p < t.cost; });
    for (; i != source.end() && i->cost <= u; i++) {
      if (!shorts && i->len == big - 2)
        continue;
      if (i->row.disjoint(occupied[d]))
        cache[d].push_back(*i);
    }
    cap[d] = u;
  }
  // When an exact prefix is available search in order. On exceeding the
  // cap keep all omitted possibilities by using a fresh unpriced search.
  bool finish(Bits taken, int left, int small, int money, int first, int d) {
    stat.calls[left]++;
    if (left == 1) {
      stat.terminal++;
      return distinct(full.skip(taken));
    }
    int price = money / left;
    if (price > cut) {
      stat.over++;
      return Direct{stat}.split(full.skip(taken), left * (big - 1) - small, left,
                                big - 1, big - 2, small);
    }
    ensure(d, price);
    for (int i = first; i < int(cache[d].size()); i++) {
      Item x = cache[d][i];
      if (x.cost > price)
        break;
      int ns = small - int(x.len == big - 2);
      if (ns < 0 || ns >= left || !x.row.disjoint(taken))
        continue;
      if (finish(taken | x.row, left - 1, ns, money - x.cost, i + 1, d))
        return true;
    }
    return false;
  }

  // Enumerate maximum classes in increasing order, resolving ties by low word.
  bool large(int d, int from, Bits used, int money, const vector<int> &pool) {
    stat.maxima[d]++;
    const int rem = goal - d;
    if (!rem) {
      if (goal == 6) {
        if (K == 8)
          throw runtime_error("six 11s");
        return Direct{stat}.split(full.skip(used), 31, 3, 12, 7);
      }
      if (goal == 5 && K == 8)
        return Direct{stat}.split(full.skip(used), 28, 3, 10, 8);
      return finish(used, K - goal, shorts, money + shorts * bonus, 0, d - 1);
    }
    int lo = required;
    if (goal != 6 && d > 2) {
      start(d, used);
      if (!(goal == 5 && K == 8)) {
        int high = (money - rem * L[pool[from]].cost + shorts * bonus) / (K - goal);
        if (high > 0 && high <= cut) {
          ensure(d, high);
          if (cache[d].empty()) {
            stat.cheap++;
            return false;
          }
          lo = max(lo, (K - goal) * cache[d].front().cost - shorts * bonus);
        }
      }
    }
    for (int i = from; i + rem <= int(pool.size()); i++) {
      const Item &row = L[pool[i]];
      if (rem * row.cost + lo > money)
        break;
      if (!row.row.disjoint(used))
        continue;
      if (large(d + 1, i + 1, used | row.row, money - row.cost, pool))
        return true;
    }
    return false;
  }

  bool root(int id, int r, int p1, int p2) {
    goal = r;
    normal = K - goal;
    shorts = r - (n - K * (big - 1));
    // All large classes below are exact except the 6+ branch. For eight
    // colours, five maxima leave the direct solver both profiles.
    if (K == 8 && r >= 5)
      required = 0;
    else if (r == 6)
      required = min({2 * p1, L.front().cost + p2, p1 + 2 * p2});
    else
      required = p1 * (normal - shorts) + p2 * shorts;
    const Item &x = L[id];
    if (x.cost * goal + required > sumTotal)
      return false;
    // There is no reduction by reflection except for a strictly cheapest
    // first row. When tied we always visit both orientations.
    bool onlyties = (K == 9 && reflect(x.row) < x.row);
    if (onlyties && (id + 1 == int(L.size()) || L[id + 1].cost > x.cost))
      return false;
    stat.roots++;
    int m = sumTotal - x.cost;
    start(1, x.row);
    vector<int> valid;
    for (int j = id + 1; j < int(L.size()); j++) {
      auto &t = L[j];
      if (t.cost * (goal - 1) + required > m)
        break;
      if (t.row.disjoint(x.row))
        valid.push_back(j);
    }
    // The pool for subsequent rows cannot be limited by the bound
    // on row two. Append all disjoint candidates for the other slots.
    int stop = m - (goal - 2) * x.cost - required;
    vector<int> suffix;
    for (int j = id + 1; j < int(L.size()) && L[j].cost <= stop; j++)
      if (L[j].row.disjoint(x.row))
        suffix.push_back(j);
    vector<int> next;
    next.reserve(4000);
    for (int it = 0; it < int(valid.size()); it++) {
      int j = valid[it];
      verify(it < int(suffix.size()) && suffix[it] == j, "prefix order");
      const auto &y = L[j];
      if (onlyties && x.cost != y.cost)
        break;
      stat.pairs++;
      Bits taken = x.row | y.row;
      int after = m - y.cost;
      int floor = required;
      if (goal != 6 && !(goal == 5 && K == 8)) {
        start(2, taken);
        int price = (after - (goal - 2) * y.cost + shorts * bonus) / normal;
        if (price <= cut) {
          ensure(2, price);
          if (cache[2].empty())
            continue;
          floor = max(floor, normal * cache[2].front().cost - shorts * bonus);
        }
      }
      int limit = after - (goal - 3) * y.cost - floor;
      next.clear();
      for (int k = it + 1; k < int(suffix.size()); k++) {
        int l = suffix[k];
        if (L[l].cost > limit)
          break;
        if (y.row.disjoint(L[l].row))
          next.push_back(l);
      }
      if (int(next.size()) < goal - 2)
        continue;
      // Level two already holds the current prefix.
      if (large(2, 0, taken, after, next))
        return true;
    }
    return false;
  }
};
int main(int argc, char **argv) {
  if (argc != 5)
    return 2;
  int q = atoi(argv[1]), nt = atoi(argv[2]), minr = atoi(argv[3]),
      maxr = atoi(argv[4]);
  if ((q != 8 && q != 9) || nt < 1 || minr < (q == 8 ? 3 : 4) || maxr > 6 ||
      minr > maxr)
    return 2;
  setup(q);
  verify(sumTotal == (q == 8 ? 2470554 : 2365304), "weights");
  maketables(nt);
  int p1 = cut + 1, p2 = cut + 1 - bonus;
  for (auto s : S)
    if (s.len == big - 1)
      p1 = min(p1, s.cost);
    else
      p2 = min(p2, s.cost - bonus);
  cout << "individual " << p1 << " " << p2 << endl;
  int reached = 0;
  for (int r = minr; r <= maxr; r++) {
    if (r < (q == 8 ? 3 : 4))
      continue;
    Stats total;
    vector<Cover> sol(nt);
    vector<Stats> per(L.size());
    distributed(int(L.size()), nt, [&](int i, int w) {
      auto &a = sol[w];
      a.stat = {};
      if (a.root(i, r, p1, p2))
        throw runtime_error("PARTITION");
      per[i] = a.stat;
    });
    for (const auto &t : per)
      total.add(t);
    cout << "result " << r << " " << total.roots << " " << total.pairs << " "
         << total.maxima[r] << " " << total.over << " " << total.local << " "
         << total.terminal << endl;
    if (q == 8 && r >= 5)
      verify(total.maxima[r] == (r == 5 ? 2142 : 0), "large rows");
    reached++;
  }
  cout << "complete " << q << " " << reached << endl;
}
\end{Verbatim}
\end{document}